\documentclass{amsart}
\usepackage{amsmath,amssymb,microtype}
\usepackage[hidelinks,pdfauthor={Yutong Zhang and Yaoran Yang},
 pdftitle={Gamma values and the ring of periods}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\PP}{\mathcal P}
\newcommand{\aq}{\overline{\mathbb Q}}

\newcommand{\dR}{\mathrm{dR}}

\newcommand{\isalg}{\mathrel{\sim_k}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\GL}{GL}
\numberwithin{equation}{section}
\begin{document}
\title[Gamma values and the ring of periods]{Gamma values and the ring of periods\\
 \normalfont\footnotesize Rational arguments, effective periods and the period field}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\date{December 13, 2026}
\begin{abstract}
Let $\PP$ be the ring of Kontsevich--Zagier periods, $F$ its fraction
field and $k=\aq$. For $N\ge3$ let $K_N$ be the field generated over
$k$ by $\pi$ and all $\Gamma(a/N)$ with $1\le a<N$, including
unreduced fractions. Assuming the period orbit theorem in the
December 2026 preprint of OpenAI, we determine the elements of $F$ and of $\PP$ algebraic
over $K_N$. In $F$ they form a purely transcendental extension of $k$
of transcendence degree $1+\varphi(N)/2$. In $\PP$ they form a ring
isomorphic to the semigroup algebra over $k$ of the nonnegative
integer-valued functions $w$ on
$(\Z/N\Z)^\times$ for which $w(h)+w(-h)$ is constant.
The proof uses Hodge--Tate cocharacters to separate the weights of
Gamma monomials. Under the same hypothesis, the periods algebraic
over $k(\pi)$ form $k[\pi]$. In particular $1/\pi\notin\PP$, and
$[F(\Gamma(a/N)):F]=N$ for $0<a<N$ with $\gcd(a,N)=1$.
Unconditionally, a classical Gamma product of denominator $14$
disproves the coprime-numerator version of a conjecture of Gun,
Murty and Rath.
\end{abstract}
\maketitle

\section{Two questions about periods}

Put $k=\aq\subset\C$. A complex number is a period if its real and
imaginary parts are absolutely convergent integrals of rational
functions with rational coefficients over semialgebraic sets defined
over $\Q$. Write $\PP$ for the ring of these numbers and $F=\Frac(\PP)$.
In particular $k\subset\PP$ and $\pi\in\PP$. Immediately after
Problem~3, Kontsevich and Zagier \cite{KZ} singled out $1/\pi$ and
$e$ as candidates for explicit nonperiods. We have $1/\pi\in F$.
Under the comparison hypotheses of \cite[Proposition~8.1]{LL},
Long and Le Blanc prove that $e$ is transcendental over $F$.

Consider Gamma values at rational arguments \cite{FresanTalk}.
The beta integral and the reflection formula give
\[
 \Gamma(1/3)^3=(2\pi/\sqrt3)B(1/3,1/3)\in\PP .
\]
Under the orbit hypothesis \textup{(O)}, the positive cube root
$\Gamma(1/3)$ lies outside $F$. In fact, Theorem~\ref{first} gives
$[F(\Gamma(1/3)):F]=3$.

We take the orbit inclusion \textup{(O)} of Section~\ref{orbit}
as a hypothesis. It is the assertion of \cite[Theorem~7.3]{OAI},
which lies outside the scope of the Comparator statements listed
in \cite{scope}. Only the result on units in Section~\ref{units}
also requires the upper bound \textup{(U)}.
Write $\mu_N$ for the group of $N$th roots of unity and $\acl(L)$ for the algebraic closure of a subfield $L$ inside $\C$.

\begin{theorem}\label{first}
Assume \textup{(O)}. Then
\[
 \PP\cap\acl(k(\pi))=k[\pi],\qquad F\cap\acl(k(\pi))=k(\pi).
\]
In particular $1/\pi$ is not a period and $\sqrt\pi$ is not a quotient
of periods. For $0<a<N$ with $\gcd(a,N)=1$,
\[
   [F(\Gamma(a/N)):F]=N.
\]
The extension of $F$ obtained by adjoining all $\Gamma(x)$ with
$x\in\Q\setminus\Z_{\le0}$ is Galois with group
$\varprojlim_{N\ge2}\mu_N$, where for $N\mid M$ the transition map
$\mu_M\to\mu_N$ is $\zeta\mapsto\zeta^{M/N}$.
\end{theorem}

Fix $N\ge3$. Put $U_N=(\Z/N\Z)^\times$ and, for $1\le a<N$, set
\[
 \gamma_a=\Gamma(a/N),\qquad w_a(h)=1-\{ha/N\}\quad(h\in U_N).
\]
Braces denote the fractional part. Write
$K_N=k(\pi,\gamma_1,\ldots,\gamma_{N-1})$. For $b,m_a\in\Q$ set
\begin{equation}\label{profile}
 A=\pi^b\prod_{a=1}^{N-1}\gamma_a^{m_a},
 \qquad w_A=b\mathbf1+\sum_{a=1}^{N-1}m_aw_a .
\end{equation}
Here $\mathbf1$ is the constant function with value one. For rational
powers we take the positive real values. Other choices multiply
$A$ by a root of unity.
We initially attach $w_A$ to the expression \eqref{profile}.
Define the lattice $D_N$ and its submonoid $D_N^+$ by
\[
 D_N=\{w\in\Z^{U_N}: w(h)+w(-h)\text{ is independent of }h\},
 \qquad D_N^+=D_N\cap\Z_{\ge0}^{U_N}.
\]

\begin{theorem}\label{main}
Assume \textup{(O)}. Each $w\in D_N$ has a representative $c_w$ of the form
\eqref{profile} with $w_{c_w}=w$. The representatives can be chosen
multiplicatively in $w$. With such a choice,
\begin{align}
 F\cap\acl(K_N)&=k(c_w:w\in D_N),\label{field}\\
 \PP\cap\acl(K_N)&=\bigoplus_{w\in D_N^+} k\,c_w .\label{ring}
\end{align}
The field in \eqref{field} is purely transcendental over $k$ of
transcendence degree $1+\varphi(N)/2$. The ring in \eqref{ring}
is isomorphic to $k[D_N^+]$.
For every expression in \eqref{profile},
\begin{align*}
 A\in F &\ \Longleftrightarrow\ w_A(h)\in\Z\quad(h\in U_N),\\
 A\in\PP &\ \Longleftrightarrow\ w_A(h)\in\Z_{\ge0}\quad(h\in U_N).
\end{align*}
For integral $b,m_a$ the integrality test reduces to
$\sum_a a m_a\equiv0\pmod N$.
\end{theorem}

For $N=3$ the weights of $\Gamma(1/3)^3$ are $2,1$. Dividing by
$\pi$ gives a period of weights $1,0$. Dividing by $\pi^2$ gives
weights $0,-1$, so under \textup{(O)} the quotient belongs to
$F\setminus\PP$.

Under the CM case of \textup{(O)}, Long and Le Blanc
\cite[Proposition~9.1]{LL} give an algebraicity criterion for Gamma
monomials and prove their linear independence over $k$ when their
weights are pairwise distinct. Our convention for the weights
amounts to replacing their index $h$ by $-h$.
See also the classical work of Rohrlich \cite{Gross}, Koblitz and
Ogus \cite{KO}, and the discussion of the Rohrlich--Lang conjecture in
\cite{Wald}. The integrals representing a period in \eqref{ring},
or the numerator and denominator of a quotient in \eqref{field},
may come from varieties unrelated to the Gamma values.
We put these integrals and finitely many CM periods in a single
period matrix. The substitutions of Section~\ref{orbit} preserve
algebraic relations over $k$, send periods to polynomials, and
multiply the chosen CM periods by monomials. The exponents of
these monomials give the two membership criteria.

\section{Coprime numerators and transcendence degree}\label{coprime}

Gun, Murty and Rath \cite[Conjecture~3.3]{GMR} conjectured that
$\Q(\pi,\gamma_a:a\in U_N)$ has transcendence degree $1+\varphi(N)/2$
over $\Q$. Extending the base field to $k$ does not change the
transcendence degree. The counterexample at $N=14$ and the upper bound in
Proposition~\ref{rank} are unconditional. Chatterjee and Dhillon
\cite{Ch} give counterexamples to related conjectures on linear
independence of logarithms of Gamma values.

\begin{proposition}\label{fourteen}
For $N=14$ one has \cite{Carlton,Nij}
\[
 \Gamma(1/14)\Gamma(9/14)\Gamma(11/14)=4\pi^{3/2}.
\]
Consequently the field generated by $\pi$ and all Gamma values at
reduced fractions of denominator $14$ in $(0,1)$ has transcendence
degree at most three. The prediction in \cite[Conjecture~3.3]{GMR}
is four.
\end{proposition}
\begin{proof}
Following Carlton \cite{Carlton}, multiply Legendre's duplication formula
\[
 \Gamma(x)\Gamma(x+1/2)=2^{1-2x}\sqrt\pi\,\Gamma(2x)
\]
for $x=1/14,9/14,11/14$. The exponent of $2$ is
$3-2(1+9+11)/14=0$. The factor multiplying $\pi^{3/2}$ is
\[
 \frac{\Gamma(1/7)\Gamma(9/7)\Gamma(11/7)}
      {\Gamma(4/7)\Gamma(8/7)\Gamma(9/7)}=4
\]
by the recurrence. The complementary numerators $13,5,3$ give no
additional transcendence by reflection, since their sine factors are
algebraic. The four remaining generators satisfy the nontrivial
relation $(\gamma_1\gamma_9\gamma_{11})^2-16\pi^3=0$.
\end{proof}

For a character $\chi$ of $U_N$, let $\chi^*$ be the primitive
Dirichlet character of conductor $f_\chi$ inducing $\chi$. Put
\[
 r_N=1+\#\{\chi:\chi(-1)=-1,\ 
 \chi^*(p)\ne 1\text{ for every prime }p\mid N,\ p\nmid f_\chi\}.
\]
\begin{proposition}\label{rank}
For $N\ge3$ one has
$\trdeg_k k(\pi,\gamma_a:a\in U_N)\le r_N$.
Under \textup{(O)} equality holds, and
$\trdeg_k K_N=1+\varphi(N)/2$.
\end{proposition}
\begin{proof}
For $a\in U_N$ the columns $w_a$ are the translates of $w_1$.
Since $w_a(h)+w_a(-h)=1$, each $w_a-\tfrac12\mathbf1$ is odd.
Thus the columns and $\mathbf1$ span a subspace of the direct sum
of the constant and odd subspaces. For an odd character $\chi$,
the Fourier coefficient of $w_1$ in the convention of summing
against $\chi$ is
\[
 \sum_{h\in U_N}\chi(h)w_1(h)
 = L(0,\chi)
 = L(0,\chi^*)\prod_{\substack{p\mid N\\p\nmid f_\chi}}
      (1-\chi^*(p)).
\]
The first identity follows from $\zeta(0,x)=\tfrac12-x$ and
$\sum_{h\in U_N}\chi(h)=0$. The functional equation and
$L(1,\overline{\chi^*})\ne0$ give $L(0,\chi^*)\ne0$.
By character orthogonality the $\chi^{-1}$-line occurs in the span
of the translates precisely when this sum is nonzero. Counting
these lines together with the constant line gives rank $r_N$ over
$\C$, hence also over $\Q$.

For each odd $\chi$, reduction $U_N\to U_{f_\chi}$ is surjective
with fibres of size $\varphi(N)/\varphi(f_\chi)$. Consequently
\[
 \sum_{h\in U_N}\chi(h)w_{N/f_\chi}(h)
  =\frac{\varphi(N)}{\varphi(f_\chi)}L(0,\chi^*)\ne0 .
\]
All translates of this column occur among the $w_a$ for $1\le a<N$.
Together with $\mathbf1$ these columns span $D_N\otimes_\Z\Q$,
of dimension $1+\varphi(N)/2$ since $h\mapsto-h$ has no fixed point.

Choose a basis from the columns under consideration. Expressing
each remaining column in this basis and clearing denominators
gives a positive power of the corresponding number as a monomial
in the basis values times an element of $k^\times$, by the
zero-weight criterion \cite{KO,Fresan} or Lemma~\ref{compare}.
This proves the upper bounds. Under \textup{(O)}, the basis values
are algebraically independent by Lemma~\ref{indep}.
\end{proof}

For instance $r_{14}=3$. The odd quadratic character of conductor
seven takes value one at two. The other two odd characters of conductor
seven are nontrivial at two, an element of order three modulo seven.
This explains the loss of one dimension in Proposition~\ref{fourteen}.

\section{Algebraic relations among periods}\label{orbit}

To test algebraic relations over $k$, we shall substitute
polynomials in auxiliary variables for a finite list of periods.
The substitutions come from a single matrix $P$ of integrals.

Fix a number field $L\subset k$. For a finite direct sum of
cohomology groups over $L$, let $P$ be the matrix of the comparison
from algebraic de Rham to Betti cohomology in algebraic de Rham
bases and rational Betti bases. Its entries are integrals over
the dual homology basis. On the Tate line
$H^1(\Gm)=\Q(-1)$ the entry is $\tau=2\pi i$.
The inclusion $k\subset\C$ identifies $2$-adic \'etale cohomology
with Betti cohomology tensored with $\Q_2$. Let $G_2$ be the
identity component of the Zariski closure of the image of
$\Gal(k/L)$ on the direct sum. Replacing $L$ by a finite extension
does not change $G_2$.

\smallskip
\noindent\textbf{Orbit hypothesis \textup{(O)}.}
For every such finite sum of cohomology groups of smooth
quasi-projective varieties, including the Tate line, there is a
$\Q$-group $G$ in Betti coordinates with $G_{\Q_2}=G_2$.
For every polynomial $f$ over $k$ in the matrix entries,
\begin{equation}\label{O}
             f(P)=0\quad\Longrightarrow\quad
             f(gP)=0\qquad (g\in G(\C)).
\end{equation}
In the notation of \cite[Theorem~7.3]{OAI}, $P=c^{-1}$ for the
Betti-to-de Rham comparison $c$. Right multiplication on $c$
corresponds to left multiplication on $P$ by the inverse group
element. Inversion is regular on $\GL$, so one can clear powers
of the determinant. We use the preservation of each relation in
\eqref{O}, which is stronger than the bound
$\trdeg_k k(P)\ge\dim G$.

\subsection{Polynomial expressions for periods}
By \cite[Lemma~12.2.4 and Theorem~12.2.1]{HMS}, each element of
$\PP$ is a $k$-linear combination of entries of comparison matrices
of untwisted relative cohomology groups $H^a(X,D)$. Here $X$ is
smooth quasi-projective and $D$ is a strict normal crossings
divisor, possibly empty. This is the effective comparison, before
inverting $2\pi i$. For finitely many periods we take a direct sum
over a common number field. The construction of
\cite[Section~8.1]{LL} reduces these pairs to smooth varieties.

\begin{lemma}\label{snc}
Assume \textup{(O)}. Then \eqref{O} holds for a finite direct sum of
the above relative groups and cohomology groups of smooth
quasi-projective varieties, with the connected $2$-adic monodromy
group of that direct sum.
\end{lemma}
\begin{proof}
Over a common number field write $D=\bigcup_{i=1}^bD_i$ and let
$\sigma_i$ cut out $D_i$ in $\mathcal O_X(D_i)$. In the direct sum of
the bundles $\mathcal O_X\oplus\mathcal O_X(D_i)$ take the variety
$R$ defined by $u_i v_i=\sigma_i$. It is quasi-projective as a
closed subvariety of the total space of a vector bundle over $X$,
and smooth by the local normal crossings coordinates.
Put $R_D=R\times_X D$ and
$R^\circ=\{\prod u_i\ne0\}\simeq X\times\Gm^b$.
The commuting retractions $r_i$ setting $(u_i,v_i)=(1,\sigma_i)$
define the idempotent $\epsilon=\prod_i(1-r_i^*)$. We have
\begin{align*}
 \epsilon H^{a+b}(R)
 &\xleftarrow{\ \sim\ }\epsilon H^{a+b}(R,R_D)\\
 &\xrightarrow{\ \sim\ }\epsilon H^{a+b}(R^\circ,R_D\cap R^\circ)
 \simeq H^a(X,D)(-b).
\end{align*}
For the first arrow, on each intersection over boundary components,
one factor has $u_iv_i=0$. Contracting the two axes to their origin
and then to $(1,0)$ gives a homotopy to the corresponding retraction.
Thus $\epsilon$ acts by zero on the first page of the spectral
sequence of the finite closed cover of $R_D$ by the inverse images
of the $D_i$. It acts nilpotently on the abutment, since the
filtration is finite. Idempotence gives $\epsilon H^*(R_D)=0$,
so the first arrow is an isomorphism by the exact sequence of the pair.

For the second arrow compare the relative direct images on $X$.
Off $D$ the spaces agree. On a small polydisc about a boundary
point trivialize the line bundles and use the vanishing $\sigma_i$
as part of a coordinate system. On its inverse image, scaling the
corresponding $u_i,v_i$ by $t\in[0,1]$ scales these base coordinates
by $t^2$. In the other factors keep $u_i$ fixed and solve for $v_i$.
At zero the whole inverse image lands over $D$ and the boundary is
preserved throughout. On $R^\circ$ scale just the base coordinates,
keeping all $u_i$ fixed. The relative cohomology of both inverse
images therefore vanishes on a basis of such polydiscs. This proves
the isomorphism on stalks. On $X\times\Gm^b$, $1-r_i^*$ kills
$H^0$ of the $i$th torus factor and is the identity on its $H^1$.
The K\"unneth formula gives the last isomorphism. All maps and
projectors are algebraic, so the Betti isomorphisms carry over to
de Rham and \'etale cohomology by comparison.

Adjoin $H^1(\Gm)$ to the absolute system. Let $\chi_T$ denote
the character on this Tate line, and let $P_\epsilon$ be the
comparison matrix on $\epsilon H^{a+b}(R)$ in compatible bases.
The comparison matrix and action on $H^a(X,D)$ are
\[
 P_{\rm rel}=\tau^{-b}P_\epsilon,\qquad
 g_{\rm rel}=\chi_T(g)^{-b}\,g|_{\epsilon H^{a+b}(R)} .
\]
Consequently a polynomial relation on the relative matrices pulls
back, after clearing powers of $\tau$, to a polynomial relation on
the absolute system. The action above is defined over $\Q$ in
Betti coordinates. Its image on the connected group is the connected
monodromy group of the relative system, by Zariski density and
closedness of algebraic group images. Applying \eqref{O} to the
absolute system proves the lemma.
\end{proof}

\subsection{Cocharacters with nonnegative exponents}

We shall use certain periods that acquire a single monomial factor
under substitution. Let $E=\Q(\mu_N)\subset k$ and identify its
embeddings with $U_N$ by fixing a primitive $N$th root of unity
$\zeta_N$. Include in the direct sum finitely many groups $H^1(A)$,
where $A$ has complex multiplication by $E$ and $H^1(A)$ has rank
one over $E$. We also allow rank-one $E$-summands
cut out by algebraic projectors with coefficients in $E$.
For external coefficients we tensor with the constant rational
vector space $E$ with its multiplication action.
Write $M_B$ for the Betti realization of such a summand $M$.
For $h\in U_N$ the eigenspace in $M_B\otimes_\Q\C$ on which
$\zeta_N$ acts by $\zeta_N^h$ is one-dimensional. Denote the first
index of its Hodge type by $p_M(h)$. At the identity embedding,
the comparison between the de Rham and Betti eigenlines is given
in $k$-bases by a scalar $P_M$, well defined up to $k^\times$.

\begin{lemma}\label{ht}
Assume \textup{(O)}. For each $h\in U_N$ there is a cocharacter,
that is, a homomorphism of algebraic groups
$\lambda_h:\Gm\to G_{\C}$, with the following properties.
On all untwisted relative and absolute cohomology its matrix is
polynomial in $t$. On $\Q(-1)$ it acts by $t$. On the identity
eigenline of every indicated $M$ it acts by $t^{p_M(h)}$.
\end{lemma}
\begin{proof}
Fix an embedding $\iota:k\hookrightarrow\C_2$, where $\C_2$ is
the completion of an algebraic closure of $\Q_2$. Enlarge $L$ to
contain $E$ and to define all the endomorphisms and projectors.
Extend $\iota\circ h^{-1}$ on $E$ to an embedding
$j:L\hookrightarrow\C_2$. Restrict the representation to the
decomposition group at the corresponding place and take its
Hodge--Tate grading, with $\Q_2(-1)$ of
index one. By the filtered de Rham comparison
\cite[Theorem~3.6]{Beilinson} its indices are the filtration indices
of algebraic de Rham cohomology after base change by $j$. For
$H^a(X,D)$ apply the comparison to the relative cone formed from
$X$ and the simplicial diagram of smooth boundary intersections.
In all these untwisted groups $F^0H_{\dR}=H_{\dR}$, so the indices
are nonnegative. Equivalently, the summand $H^a(X,D)(-b)$ in
Lemma~\ref{snc} has indices at least $b$ before removing the twist.
On the $h$-eigenspace in de Rham cohomology an element $e\in E$
acts by $h(e)$. After base change it acts by $j(h(e))=\iota(e)$.
Thus the index on the fixed $\iota$-eigenline is $p_M(h)$.

Let $t$ act by $t^r$ on the summand of index $r$. To see that this
action lies in the global Zariski closure after extension of scalars,
recall that the Hodge--Tate grading respects tensor products, duals
and Galois-stable subspaces.
By Chevalley's theorem the closure is the stabilizer of a line in
an algebraic representation of the ambient general linear group.
In characteristic zero such a representation is a summand of a
finite sum of tensor products of the standard representation and
its dual. The line is stable under the decomposition group, hence
under the grading. The cocharacter has connected image
and therefore lies in $G_2$ after scalar extension. Transport to $\C$
by a field isomorphism $\C_2\simeq\C$ extending $\iota^{-1}$ on
$\iota(k)$. Both algebraically closed fields have transcendence
degree $2^{\aleph_0}$ over the respective copies of $k$, so the
isomorphism exists by a choice of transcendence bases.
Since the group is rational in Betti coordinates, the target
group is the one in \eqref{O}. A representation of $\Gm$ with
nonnegative indices has polynomial matrix entries in any basis.
\end{proof}

Fix an ordering of $U_N$ and use independent variables $t_h$.
For $w\in\Z^{U_N}$ write $t^w=\prod_h t_h^{w(h)}$. In the product
\begin{equation}\label{motion}
               g(t)=\prod_{h\in U_N}\lambda_h(t_h)
\end{equation}
the factors need not commute.
Each factor acts by a scalar on every selected eigenline. Hence
the substitution $P\mapsto g(t)P$ sends
\[
 P_M\longmapsto P_Mt^{p_M},\qquad
 \pi\longmapsto\pi\prod_h t_h .
\]
For a chosen presentation of $x\in\PP$ it gives a polynomial
$X(t)$ with $X(\mathbf1)=x$. For $x\in F$ it gives a rational
function regular at $\mathbf1$. By \eqref{O}, every polynomial
relation over $k$ among the entries remains an identity on the
torus, hence an identity of rational functions. For quotients
we first clear the denominators, which are nonzero at $\mathbf1$.

For example, suppose $1/\pi\in\PP$. Using a single cocharacter
in the relation $\pi(1/\pi)=1$ gives $\pi tX(t)=1$ for every
$t\in\C^\times$, with $X\in\C[t]$. Evaluating this polynomial identity
at $t=0$ gives $0=1$.

\section{Cyclotomic CM periods}\label{CM}

For nonzero numbers $u,v$ write $u\isalg v$ if $u/v\in k^\times$.
We construct a quotient of periods for each $w\in D_N$ and a
period for each $w\in D_N^+$. These constructions and the
comparisons up to $k^\times$ are unconditional.

\subsection{Comparison of lines}

Consider tensors of $H^1$ of abelian varieties over $k$, their duals,
Tate lines and direct summands defined by algebraic projectors.
We require the $E$-action to respect the Hodge structure and to
act compatibly on the Betti and de Rham realizations under comparison.
For an object of rank one over $E$, the weight function records the
first Hodge index at every embedding. Complex conjugation shows
that the second index at $h$ is the first at $-h$.
We take the period at the identity embedding. Tensor products
over $E$ add weight functions and multiply periods up to $k^\times$,
since the separability idempotent of $E$ selects the factors
with matching embeddings in the tensor product over $\Q$.
The $E$-linear dual negates the weight function and inverts the
period. The trace pairing identifies its underlying rational
space with the rational dual.

\begin{lemma}\label{same}
Two such lines with the same weight function have periods whose
ratio belongs to $k^\times$.
\end{lemma}
\begin{proof}
Any $E$-linear Betti isomorphism between the lines is an isomorphism
of rational Hodge structures, since it respects every eigenspace
and its bidegree. In the ambient tensor construction it is a rational
Hodge tensor, using the projectors to extend it by zero.
Polarization, K\"unneth and the use of separate copies of each
abelian variety realize this tensor as a Hodge class on an abelian
variety with the appropriate Tate twist. By Deligne's theorem
\cite[Theorem~2.11]{Deligne} this class over $\C$ is absolute Hodge.
By \cite[Proposition~2.9 and the definitions following Remark~2.10]{Deligne},
applied to the model over the algebraically closed field $k$, its
de Rham component is defined over $k$. On the identity eigenlines
the Betti and de Rham maps therefore have scalars
$a_B,a_{\dR}\in k^\times$. If the two periods are $P_1,P_2$,
compatibility with comparison gives $a_BP_1=P_2a_{\dR}$.
\end{proof}

\subsection{The Fermat periods}

For $1\le j\le N-2$ put $B_j=B(1/N,j/N)$ and let $C_N$
be the smooth projective Fermat curve $x^N+y^N=1$ in affine
coordinates. A rank-one $E$-summand of $H^1(C_N)\otimes_\Q E$
has period $B_j$ up to
$k^\times$, with weight function
\begin{equation}\label{carry}
 d_j(h)=\mathbf 1_{\{\{h/N\}+\{jh/N\}<1\}}
       =w_1(h)+w_j(h)-w_{j+1}(h).
\end{equation}
We use the computation in \cite[Appendix]{Gross} and
\cite[Section~9.2]{LL}. On $C_N$ the forms
$x^{a-1}y^{b-N}\,dx$, $a,b\ge1$, $a+b<N$, are regular. At $y=0$
use $x^{N-1}dx=-y^{N-1}dy$, and at infinity the order is
$N-a-b-1$. Their distinct diagonal characters and the genus formula
show that they form a basis of holomorphic differentials. Their
conjugates give the complementary characters in $H^1$.
If $\sigma_x,\sigma_y$ multiply the indicated coordinates by
$\zeta_N$, the projector
\[
 N^{-2}\sum_{r,s=0}^{N-1}\zeta_N^{-r-js}
                 (\sigma_x^r\sigma_y^s)^*
\]
on $H^1(C_N)\otimes_\Q E$ selects the character $(h,hj)$ at the
embedding $h$ of the coefficient field. The two residues and their
sum are all nonzero modulo $N$. Their least positive representatives sum
to less than $N$ precisely in the holomorphic case. This gives
\eqref{carry}. The identification of $H^1(C_N)$ with the first
cohomology of its Jacobian puts this summand in the class of
objects considered in Lemma~\ref{same}.

Let $\delta$ be the positive arc from $(0,1)$ to $(1,0)$.
The substitution $s=x^N$ gives $\int_\delta y^{j-N}\,dx=B_j/N$.
Since $\sigma_x$ fixes the initial point and $\sigma_y$ fixes
the final point, $(1-\sigma_{x*})(1-\sigma_{y*})\delta$ is a cycle.
The integral over it is
$(1-\zeta_N)(1-\zeta_N^j)B_j/N\ne0$.
Thus evaluation on this cycle gives a nonzero Betti functional
on the identity eigenline, proving the period formula.

Multiplying $B_j=\gamma_1\gamma_j/\gamma_{j+1}$ for $1\le j<a$
gives $\prod_{j=1}^{a-1}B_j=\gamma_1^a/\gamma_a$.
Taking $a=N-1$ and using the reflection formula gives
\begin{equation}\label{beta}
 \gamma_1^N=\frac{\pi}{\sin(\pi/N)}\prod_{j=1}^{N-2} B_j,
 \qquad
 \gamma_a=\gamma_1^a\bigg/\prod_{j=1}^{a-1} B_j .
\end{equation}
Summing \eqref{carry} gives $\sum_{j=1}^{N-2}d_j=Nw_1-\mathbf1$.
The Tate line with coefficients in $E$ has weight function
$\mathbf1$ and period $\tau\isalg\pi$. Hence $\gamma_a^N$ is,
up to $k^\times$, a tensor period of weight $Nw_a$.

For \eqref{profile}, take $\ell=Nq$ where $q$ is a positive
common denominator of $b$ and all $m_a$. Formula~\eqref{beta}
writes $A^\ell$ as a Laurent monomial in $\pi$ and the $B_j$ with
coefficient in $k^\times$. Its weight is $\ell w_A$. Negative
powers correspond to duals, so this expression gives an element
of $F$. Denote the resulting rational expression in the comparison
entries by $R_A(P)$. Under \textup{(O)}, substitution by
\eqref{motion} gives
\[
 R_A(P)=A^\ell,\qquad R_A(g(t)P)=A^\ell t^{\ell w_A}.
\]

\begin{lemma}\label{compare}
If $w_A=0$ then $A\in k^\times$. For each $w\in D_N$ there is a
product $P_w$ of CM periods and their inverses with function $w$.
It belongs to $F$ and can be taken in $\PP$ when $w\in D_N^+$.
Every expression in \eqref{profile} of weight $w$ is an algebraic
multiple of $P_w$.
\end{lemma}
\begin{proof}
If $w_A=0$, compare $A^\ell$ with the trivial $E$-line by
Lemma~\ref{same} and use the algebraic closedness of $k$.
For $w\in D_N^+$ put $s=w(h)+w(-h)$. A CM type on $E$ selects
one embedding from each pair $\{h,-h\}$. For each pair put $h$
in exactly $w(h)$ of the $s$ types $\Phi_1,\ldots,\Phi_s$ and
$-h$ in the others. Then $w=\sum_{i=1}^s\mathbf1_{\Phi_i}$.
The empty sum gives the trivial line. Every such type is realized
on $H^1$ of a CM abelian variety over $k$ with its $E$-action
\cite[Proposition~3.12 and Corollary~7.10]{Milne}.
The product of these $H^1$ periods belongs to $\PP$ by the
effective comparison \cite[Theorem~12.2.1]{HMS} and has weight $w$.
This is the rank-one case of the construction of Abdulali \cite{Abd}.
For general $w$, choose $m\ge0$ with $w+m\mathbf1\in D_N^+$.
The periods of a CM type and its complex conjugate have product
algebraically proportional to $\pi$ by Lemma~\ref{same}, since
their weight functions sum to $\mathbf1$. Dividing the period
for $w+m\mathbf1$ by the $m$th power of this product gives $P_w$.
Finally $(A/P_w)^\ell\in k^\times$ by Lemma~\ref{same}, so
$A/P_w\in k^\times$.
\end{proof}

The column calculation in Proposition~\ref{rank} realizes every
$w\in D_N$ by \eqref{profile} with rational exponents. Choose
representatives $c_i$ for a $\Z$-basis $v_1,\ldots,v_d$ of $D_N$
and put $c_{\sum_i n_i v_i}=\prod_i c_i^{n_i}$ for $n_i\in\Z$.
This gives a multiplicative choice. By Lemma~\ref{compare} each
$c_i$ is a product of CM periods and their inverses times a
constant in $k^\times$. Under \textup{(O)}, substitution in these
expressions by \eqref{motion} gives
\begin{equation}\label{scaling}
                 c_i\longmapsto c_i t^{v_i}.
\end{equation}

\section{Algebraic independence and descent}

\begin{lemma}\label{indep}
Assume \textup{(O)}. Expressions of the form \eqref{profile}
with linearly independent weight functions over $\Q$ are algebraically
independent over $k$.
\end{lemma}
\begin{proof}
Let $A_1,\ldots,A_r$ have $\Q$-linearly independent weights
$w_1',\ldots,w_r'$. Choose $\ell$ as above for all the $A_i$.
A polynomial relation over $k$ among their $\ell$th powers gives,
by \eqref{O} applied to the expressions $R_{A_i}$ in one system,
\[
 \sum_{\nu} a_\nu\left(\prod_{i=1}^r A_i^{\ell\nu_i}\right)
             t^{\ell\sum_i\nu_i w_i'}=0 .
\]
The exponents are distinct and each $A_i$ is nonzero. Thus every
$a_\nu$ vanishes. Taking positive integral powers preserves
transcendence degree.
\end{proof}

Write $t^v$ for Laurent monomials in $s$ independent variables.
A sublattice $D\subset\Z^s$ is saturated if $\Z^s/D$ is torsion-free.

\begin{lemma}\label{pull}
Let $v_1,\ldots,v_d$ be a basis of a saturated sublattice $D$,
and let $c_1,\ldots,c_d\in\C^\times$ be algebraically independent
over $k$. Set $K=k(c_1t^{v_1},\ldots,c_dt^{v_d})$.
If $X\in\C(t_1,\ldots,t_s)$ is algebraic over $K$, then $X\in K$.
If, in addition, $X$ is polynomial in $t$, it is a finite $k$-linear
combination of $c_w t^w$ with
$w\in D\cap\Z_{\ge0}^s$, where $c_{\sum a_iv_i}=\prod c_i^{a_i}$.
\end{lemma}
\begin{proof}
Since $\Z^s/D$ is free, lifts of a basis of the quotient extend
$v_1,\ldots,v_d$ to a basis of $\Z^s$. Set $y_i=c_it^{v_i}$,
taking $c_i=1$ for $i>d$. This gives an invertible Laurent change
of variables. Since $\C(y_1,\ldots,y_s)$ is purely transcendental
over $\C(y_1,\ldots,y_d)$, an element algebraic over the latter
belongs to it. Let $\operatorname{Aut}(\C/k)$ act on the
coefficients in these coordinates, fixing the $y_i$. The orbit
of $X$ is finite because its equation has coefficients in
$k(y_1,\ldots,y_d)$. Fix a monomial order and write $X$ as a
quotient of coprime polynomials with leading coefficient of the
denominator equal to one. Uniqueness gives each coefficient a
finite orbit. A transcendental number has infinite orbit over $k$,
as is seen by extending it to a transcendence basis and translating
it by integers. Thus the coefficients belong to $k$.

If $X$ is polynomial in $t$, it is a Laurent polynomial in all the
$y_i$. Since $X\in k(y_1,\ldots,y_d)$, uniqueness of the Laurent
expansion excludes all variables $y_i$ with $i>d$ and shows that
every coefficient is fixed by $\operatorname{Aut}(\C/k)$.
Thus the coefficients lie in $k$. Returning to $t$, the basis
property ensures that distinct monomials remain distinct.
Polynomiality excludes all negative exponents.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The equations defining $D_N$ exhibit it as the kernel of an
integer matrix. The quotient is isomorphic to the image of the
matrix, hence is torsion-free. The $c_i$ are algebraically independent
by Lemma~\ref{indep}. The fields $K_N$ and $k(c_1,\ldots,c_d)$ have
the same algebraic closure in $\C$. In one direction this follows
from the rational exponents in the choice of $c_i$. In the other,
$Nw_a$ and $\mathbf1$ lie in $D_N$, so Lemma~\ref{compare} identifies
$\gamma_a^N$ and $\pi$ with algebraic multiples of the corresponding
basis products.

Given $x\in F\cap\acl(K_N)$, choose a nonzero equation
$H(c_1,\ldots,c_d,x)=0$ with $H\in k[Y_1,\ldots,Y_d,Z]$ of positive
degree in $Z$. Write $x=u/v$ with $u,v\in\PP$ and $v\ne0$.
Use one system for $u,v$ and the CM periods representing the
$c_i$. By \eqref{O}, \eqref{motion} and \eqref{scaling},
\[
                  H(c_1t^{v_1},\ldots,c_dt^{v_d},X(t))=0 .
\]
The substituted leading coefficient is nonzero because the $v_i$
are independent. Lemma~\ref{pull} applies. On evaluating at
$\mathbf1$ we obtain $x\in k(c_1,\ldots,c_d)$, since no nonzero
denominator over $k$ vanishes at the algebraically independent $c_i$.
If $x\in\PP$, use a polynomial presentation at the outset.
The last part of Lemma~\ref{pull} gives exactly the asserted support
in \eqref{ring}. Conversely all the indicated elements are present by
Lemma~\ref{compare}. Distinct $w$ give distinct Laurent monomials
in the algebraically independent $c_i$, hence a direct sum.
The rule $c_wc_{w'}=c_{w+w'}$ identifies it with $k[D_N^+]$.

Suppose $A\in F$. Represent $A$ by a quotient $S(P)$ of two
periods, adjoining the periods in $R_A(P)$ to the same system.
Clearing denominators in $S(P)^\ell-R_A(P)=0$ gives a relation
over $k$. Hence \eqref{O} gives
\[
 X(t)^\ell=A^\ell t^{\ell w_A},\qquad X(t)=S(g(t)P).
\]
Taking orders along $t_h=0$ gives $\operatorname{ord}_{t_h=0}X=w_A(h)$.
This is an integer, and is nonnegative if $A\in\PP$ and we choose
$S$ polynomial. Conversely $w_A(h)+w_A(-h)=2b+\sum_a m_a$, so
integral weights lie in $D_N$. Lemma~\ref{compare} now proves both
sufficiency statements. Applying the same identity with $S$ constant
to $A/B$ whenever $A/B\in k^\times$ shows that $w_A=w_B$.
For integral exponents $w_A(h)\equiv-h\sum_a a m_a/N\pmod{\Z}$.
Taking $h=1$ gives the stated integrality criterion.
\end{proof}

\section{The field extension and its Galois action}

\begin{proof}[Proof of Theorem~\ref{first}]
Let $x\in F$ be algebraic over $k(\pi)$. Choose a nonzero
$H\in k[Y,Z]$ with $H(\pi,x)=0$. Adjoin the Tate line and use one
cocharacter from Lemma~\ref{ht}. Then $H(\pi t,X(t))=0$ by
\eqref{O}. Since $\pi t$ is transcendental over $k$, this is a
nonzero equation over $k(\pi t)$.
Lemma~\ref{pull} in one variable, with $c_1=\pi$ and $v_1=1$,
gives $X(t)\in k(\pi t)$, and $X(t)\in k[\pi t]$ for a period.
Evaluation at one and the transcendence of $\pi$ give the first two
equalities. In $k(T)$, $1/T$ has a pole at zero and $T$ has odd
order there. Thus $1/\pi\notin k[\pi]$ and $\pi$ is not a square
in $k(\pi)$.

For $N\ge2$ write $\gamma_a=\Gamma(a/N)$ for $1\le a<N$ and put
$F_N=F(\gamma_1)$. For $N\ge3$, \eqref{beta} gives
$\gamma_1^N\in F$ and $\gamma_a/\gamma_1^a\in F^\times$.
For $0<d<N$ the weight $w_{\gamma_1^d}(1)=d-d/N$ is not integral,
so $\gamma_1^d\notin F$. For $N=2$ the corresponding statements
follow from $\Gamma(1/2)^2=\pi$ and $\sqrt\pi\notin F$.
Since $F$ contains all roots of unity, $F_N$ is the splitting field
of $X^N-\gamma_1^N$. Its Galois group embeds in $\mu_N$ by
$\sigma\mapsto\sigma(\gamma_1)/\gamma_1$. An image of order $d<N$
would fix $\gamma_1^d$, a contradiction. Thus $[F_N:F]=N$.
The action on $\gamma_a$ is by the $a$th power of this character.
For $\gcd(a,N)=1$ the character is faithful, so the orbit of
$\gamma_a$ has size $N$ and $[F(\gamma_a):F]=N$.

For $N\mid M$ we have
\[
 \Gamma(1/N)/\Gamma(1/M)^{M/N}\in F^\times
\]
by \eqref{beta} at level $M$ if $M\ge3$, and trivially for $M=2$.
Thus $F_N\subseteq F_M$ and restriction sends $\zeta$ to
$\zeta^{M/N}$. The values at positive integers are factorials,
and the recurrence reduces every nonintegral rational argument to
one in $(0,1)$ up to a factor in $\Q^\times$. The required extension
is therefore the directed union of the $F_N$, with Galois group
the stated inverse limit.
\end{proof}

\begin{corollary}
Assume \textup{(O)}. For a finite list $x_i\in\Q\cap(0,1)$ and
integers $n_i$, the degree over $F$ of $\prod_i\Gamma(x_i)^{n_i}$
is the denominator of
$\sum_i n_ix_i$ in lowest terms. Values of such products with
distinct sums in $\Q/\Z$ are linearly independent over $F$.
\end{corollary}
\begin{proof}
Choose a common denominator $N$ for all arguments in the products
under consideration and write $x_i=a_i/N$. Each product lies in
$F^\times\gamma_1^r$, where $0\le r<N$ and
$r\equiv\sum_i n_i a_i\pmod N$. Its character has order
$N/\gcd(r,N)$, the reduced denominator of $\sum_i n_ix_i$.
Distinct sums modulo $\Z$ give distinct members of the $F$-basis
$1,\gamma_1,\ldots,\gamma_1^{N-1}$ up to nonzero factors in $F$.
\end{proof}

\section{Units in the ring of periods}\label{units}

Murty and Rath \cite[p.~114]{MR} ask whether every unit of $\PP$
is algebraic. For every direct sum of absolute cohomology
groups as in Section~\ref{orbit}, we now assume the upper bound
\begin{equation}\label{upper}
                       \trdeg_k k(P)\le\dim G .\tag{U}
\end{equation}
For the relation of this bound to the comparison theorem,
see \cite[Sections~8.4--8.5]{LL}.

\begin{proposition}
Assuming \textup{(O)} and \textup{(U)}, $\PP^\times=k^\times$.
\end{proposition}
\begin{proof}
Take $x,y\in\PP$ with $xy=1$. First let $P$ be the comparison
matrix of the absolute system used in Lemma~\ref{snc} to present
$x$ and $y$. Let $V$ be the Zariski closure over $k$ of $P$ in
$\GL$. The variety $V$ is irreducible over the algebraically closed
field $k$, hence geometrically irreducible. By \textup{(O)},
$V_\C$ contains the closed translate $G_\C P$. Since $P$ is
invertible, \textup{(U)} gives
\[
 \dim(G_\C P)=\dim G\le\dim V=\trdeg_k k(P)\le\dim G .
\]
Thus $V_\C=G_\C P$.

Projection to the summands and division by the Tate factors in
Lemma~\ref{snc} define a regular map over $k$ on $V$, since the
Tate entries are invertible there. Its image after base change is
the orbit of the relative comparison matrix, a translate of a
closed algebraic subgroup. This image is the entire relative
locus. Indeed, the absolute matrix is a generic point of $V$ over
$k$, so the closure of its image over $k$ is the closure of the
image of $V$. Formation of the latter closure commutes with
extension of scalars, since it is defined by the kernel of the map
on coordinate rings. Henceforth $P$ and $G$ refer to the relative
system, including the absolute summands used for $x$ and $y$.

After a finite extension of $L$ we may assume that the Zariski
closure of the Galois image is connected and that all boundary
components are defined over $L$. Choose a good finite place away
from $2$, with residue cardinality $q$, at which all smooth strata
have good models and their cohomology commutes with base change.
Such places exist by spreading out and generic base change.
By the weight theorem \cite{Weil}, the geometric Frobenius
eigenvalues on $H^j$ of each smooth stratum have weights at least $j$.

For a pair $(X,D)$ write $D_I=\bigcap_{i\in I}D_i$ and
$D_\varnothing=X$. The relative complex gives the Galois-equivariant
spectral sequence
\[
 E_1^{p,j}=\bigoplus_{|I|=p}H^j(D_I,\Q_2)
 \quad\Longrightarrow\quad H^{p+j}(X,D;\Q_2),
\]
where the cohomology is geometric \'etale cohomology.
In total degree $a$, only $E_1^{a,0}$ can contribute weight zero.
The last step of the decreasing filtration is a subspace
isomorphic to $E_\infty^{a,0}$. It is a subquotient of a permutation
representation on connected components, so the Galois image on
it is finite. The connected group therefore fixes it pointwise.
All Frobenius weights on the quotient are strictly positive.

The semisimple part of geometric Frobenius belongs to $G_2$.
Write its eigenvalues in a diagonalizing basis as $\alpha_i$.
Fix a complex embedding $\iota_\infty$ of the number field they
generate and define the integers $w_i$ by
$|\iota_\infty(\alpha_i)|=q^{w_i/2}$.
Every relation $\prod_i\alpha_i^{n_i}=1$ implies $\sum_i n_iw_i=0$.
The diagonal matrix $\lambda(t)=\operatorname{diag}(t^{w_i})$
therefore satisfies the character equations defining the Zariski
closure of the cyclic group generated by the semisimple part.
This gives a cocharacter, which we transport to $\C$ as in
Lemma~\ref{ht}. Since $w_i\ge0$, the matrix extends to $t=0$.
Its value $\lambda(0)$ is the projector onto the weight-zero
subspace, so $g\lambda(0)=\lambda(0)$ for every $g\in G(\C)$.

Write $x=X(P)$ and $y=Y(P)$ with $X,Y$ polynomials over $k$ in
the relative comparison entries. For $g\in G(\C)$ and
$t\in\C^\times$, \eqref{O} gives
\[
 X(g\lambda(t)P)\,Y(g\lambda(t)P)=1 .
\]
Both factors are polynomials in $t$ and hence constant, since
their product is one. Evaluating at $t=1$ and $t=0$ gives
\[
 X(gP)=X(g\lambda(0)P)=X(\lambda(0)P).
\]
Thus $X$ is constant on the full locus of $P$ over $k$.
This nonempty variety has a $k$-point, so the constant $x$ belongs
to $k$. Conversely $k^\times\subseteq\PP^\times$.
\end{proof}

\section*{AI disclosure}
\noindent GPT-6.3 Astra supplied the proof. The authors revised and formalized it.

\end{document}